\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Hidden Randomness in Coordination Games},pdfauthor={Tohid Atashbar}]{hyperref}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\DeclareTextCommandDefault{\textsection}{\ensuremath{\mathsection}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}

\newcommand{\TC}{\operatorname{TC}}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\lp}{\log_2^+}

\title{Hidden Randomness in Coordination Games}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily
represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version v1.0, 11 December 2026}

\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
\noindent A designer who sends correlated private messages can generate them from a hidden common random seed. How much shared randomness is needed to make adoption survive the least equilibrium when favorable news is rare? For every fixed binary-action game with strategic complementarities and a dominant high action in the favorable state, a finite recursive test separates three cases: implementation is impossible at sufficiently small favorable-state probabilities \(p\), common randomness stays bounded, or its minimum cost is \(\log_2(1/p)+O(1)\). Feasibility itself follows from the sequential obedience condition of Morris, Oyama and Takahashi; the cost classification is new. The test applies to both Shannon entropy of the actual seed and its mutual information with the joint messages. A sequence of linear programs gives every growing term of total correlation up to bounded error, including iterated logarithms. The number of growing terms is at most the number of players minus one, and this bound is attained. For submodular cost potentials we also characterize the joint frontier between hidden randomness and actual dependence: hierarchical reuse of binary digits attains a sharp lower envelope. Along this frontier each bit of hidden randomness saved costs one more bit of dependence among the messages, up to a bounded error. A finite program also gives the joint leading region for prescribed outcomes in nonpotential games.
\end{abstract}



\section{Introduction}
A planner may be able to overcome coordination failure only by correlating the information received by different players. There are two costs in doing so. One is the entropy of the hidden random seed that makes the correlation possible. The other is the dependence actually present in the resulting messages. These costs differ: reusing a random bit in two parts of a market can reduce the planner's seed budget while making the private messages more dependent. This paper asks when a designer needs a growing seed at all, and how these two costs trade off.

The first result resolves the fixed-game rate problem for every finite binary-action supermodular game with two payoff states and a strictly dominant high action in the favorable state. As the favorable-state prior \(p\) vanishes, either full adoption in the other state is impossible, its seed entropy stays bounded, or its minimum seed entropy grows by exactly one bit for each halving of \(p\), up to bounded error. Which games are feasible follows from the sequential obedience characterization of Morris, Oyama and Takahashi \cite{MOT}; the separation of bounded from logarithmic cost is new. A recursive test distinguishes the cases. It begins with sequential gains, then separates actors whose expected gains cannot be strictly positive. These actors can be deleted if they can be inserted into a reduced adoption order while receiving exactly zero bad-state gain. If not, the closest pair of private activation ranks, on a common rank scale, must lie within an expected distance of order \(p\). This forces logarithmic shared randomness, even when the seed is not discrete and we charge only its mutual information with the labels. Observed dependence has a richer expansion. A sequence of order programs computes every unbounded term, from the leading logarithm to its iterates, and there are at most as many positive terms as players minus one; this bound is attained. The dependence expansion also applies to a prescribed bad-state law of adopting coalitions, not just full adoption. The trichotomy is specific to full adoption: for a prescribed law the leading hidden cost can be a fraction of \(\log_2(1/p)\) (Theorem~\ref{thm:generaljoint}).

The second result considers a class with sharp information prices even when payoffs vary with \(p\). A cut price tells us how tightly an actor's private signal must agree with another's. We characterize how to combine those pairwise requirements when the designer has a restricted seed budget. The answer is a piecewise-linear frontier with slope minus one and then zero. A hierarchical private experiment attains it: use the same random digits on paths where incentives demand agreement, and reuse or duplicate digits across paths according to how much hidden randomness is available. This works even for signed cost potentials arbitrarily close to strict infeasibility.

\paragraph{Literature.}
The initial permutation-lottery test is the sequential-obedience condition of Morris, Oyama and Takahashi \cite{MOT}: by their Theorem~1 and Theorem~A.1, full adoption in \(B\) with all-high play in \(G\) is implementable in the smallest equilibrium for every \(p>0\) exactly when a weak lottery exists, so the first two sentences of Theorem~\ref{thm:classification} restate their result in our setting. The two seed constructions of Section~\ref{sec:feas} are theirs: their Appendix~A.1.2 draws a common geometric counter and a random order, and their Supplement~B.2.4 replaces the geometric counter by a uniform one. Their Supplement Proposition~B.5 shows that a bounded number of types cannot implement such outcomes as the dominance state becomes unlikely, and their Section~6.5 leaves open the smallest number of types. We measure the same requirement by the entropy of the hidden seed rather than by the number of types, and the recursive test decides whether this entropy stays bounded. Mathevet, Perego and Taneva \cite{MPT} study robust information design in games. The electronic-mail game \cite{Rubinstein} illustrates why private histories and higher-order beliefs matter; here the message law and its randomness cost are endogenous. Our companion text \emph{The Cost of Private Correlation in Coordination Games} (Zenodo, 2026) \cite{AtCorr} derives the forest formula for observed total correlation, without restricting the latent seed. From it we use, as stated there, the strict feasibility test and the properties of the principal slack partition for submodular costs, and the recursive split construction with its pair-scale comparison. The frontier below prices that restriction as a separate resource. Four further companion texts by the same author count private messages rather than random bits: \cite{AtMsg} gives a sharp rate for the number of messages, \cite{AtFin} decides exact and bounded-alphabet implementation, \cite{AtCap} separates bounded, logarithmic and larger message budgets for the value of the designer, and \cite{AtExp} finds iterated-logarithm terms in expected communication. The iterated logarithms here concern dependence as the prior vanishes, not message length as the payoff error vanishes. Entropy as a constraint on strategic randomization goes back to Neyman and Okada \cite{NO99,NO00}; Gossner and Tomala \cite{GT07} and Gossner, Hern\'andez and Neyman \cite{GHN06} price secret correlation and communication resources by entropy in repeated games. Halac, Lipnowski and Rappoport \cite{HLR} use a hidden random ranking to implement team effort uniquely. These works do not study the hidden randomness a designer needs to remove coordination failure in the least equilibrium.

Wyner's common information \cite{Wyner} uses the seed's mutual information with a given source. Total correlation is Watanabe's multivariate measure \cite{Watanabe}. G\'acs and K\"orner \cite{GK} showed that common randomness extractable from both sources is typically far below mutual information, and Cuff \cite{Cuff13} characterizes the trade-off between common randomness and communication rates needed to synthesize a given channel. Our frontier between hidden seed entropy and observed dependence is a one-shot, incentive-constrained analogue in which the planner also chooses the law. Kumar, Li and El Gamal \cite{KLE} study exact generation and distinguish one-shot seed entropy from an asymptotic coding rate; we use the one-shot convention. Coordination capacity \cite{CPC} similarly takes the target law as given. In our model the planner may choose any law compatible with the desired least equilibrium. The present classification is not a statement that the two one-shot costs coincide for a given law.

\section{Model}\label{sec:model}
There are \(n\) actors, \(V=\{1,\ldots,n\}\), and two states \(G,B\), with probabilities \(p,q=1-p\) and odds \(r=p/q\). Write \(d_i(A)\) for actor \(i\)'s gain from adoption in \(B\) when the other adopters form \(A\); this function is nondecreasing in \(A\). The gains in \(G\) are also nondecreasing and lie in \([g_-,g_+]\), with \(g_->0\). A designer observes the state and draws private labels \(T=(T_i)\). The bad-state law is conditionally product given a hidden mediator seed \(Z\). Players observe their own label, not \(Z\). We consider full adoption in \(B\) at the least Bayes--Nash equilibrium, found by starting all-low and iterating strict type best responses. Ties keep inactive types low. All signal alphabets used to implement the results are finite; an infinite intermediate law may be truncated.

Write \(H_B\) for bad-state entropy and let \(h\) be either \(H_B(Z)\) or \(I_B(Z;T)\). The first cost uses an actual discrete seed; the second allows arbitrary latent spaces supporting regular conditional laws. Let
\[
 \TC_B(T)=\sum_i H_B(T_i)-H_B(T).
\]
All logarithms and information are in bits. Unless stated otherwise there is no public signal. With public signal \(P\), all three costs mean their bad-state conditional values averaged over \(P\). Common keys observed by the players are not hidden seed bits.

Any strict activation process gives a serial order of active player types; ties within a strict batch can be broken arbitrarily. For full bad adoption, in each bad draw the realized types appear in a permutation \(\pi\) of the players, giving actor \(i\) the order gain \(v_i(\pi)=d_i(\{j:j\text{ precedes }i\text{ in }\pi\})\). For any label, this is the gain used at its activation, not necessarily the gain after the full order. The bad-state gain signed measure on own types has negative mass at most \(g_+r\) for each actor. Indeed each type's shortfall is paid by its unconditional good-state contribution, and the sum of those contributions in bad-state units is at most \(g_+r\). More generally we say an ordered law has debit at most \(\varepsilon\) if this negative mass is at most \(\varepsilon\) per actor.

\section{A fixed-game classification}\label{sec:classification}
Call a lottery over permutations \emph{weakly feasible} if every mean \(v_i\) is nonnegative, and \emph{strict} if all are positive. Consider the following test, applied recursively to the bad-state gain table.
\begin{enumerate}
 \item If there is no weakly feasible lottery, reject feasibility. If there is a strict lottery, accept bounded randomness. An empty residual game also accepts.
 \item Otherwise choose a nonzero \(\lambda\ge0\) with \(\max_{\pi}\lambda\cdot v(\pi)=0\). Let \(T_0\) be its positive-weight actors and \(U=V\setminus T_0\). For \(A\subseteq U\) form \(C(A)\) by repeatedly adding actors \(i\in T_0\) with \(d_i(A\cup C)=0\), starting with \(C=\varnothing\).
 \item If \(C(U)\ne T_0\), declare logarithmic cost. Otherwise delete \(T_0\) and run the test on \(U\) with gains \(d_i'(A)=d_i(A\cup C(A))\).
\end{enumerate}

\begin{theorem}[Fixed-game trichotomy]
\label{thm:classification}
For a fixed finite game, full adoption in \(B\) is feasible for all \(p>0\) if the initial lottery test is weakly feasible. Otherwise it is infeasible at all sufficiently small \(p\). Among the weakly feasible games, the recursive test identifies whether the infima of both hidden costs stay bounded or both equal \(\log_2(1/p)+O(1)\) as \(p\downarrow0\). In the bounded class the infimum of \(\TC_B\) stays bounded, and in the other class it is \(\Theta(\log(1/p))\). The test takes polynomial time in the size of explicitly tabulated rational gain data. The conclusions also hold for the averaged, conditional costs with free public disclosure.
\end{theorem}

The first two sentences restate, in our setting, the sequential obedience characterization of Morris, Oyama and Takahashi \cite[Theorem~1 and Theorem~A.1]{MOT}: the good state, where the high action is dominant, adds strictly positive mass to every obedience inequality. We keep the short argument below because its constructions are used later. The recursive test, the two cost classes, the statements on \(\TC_B\) and those on public disclosure are new.

The polynomial statement is for explicit tables, not for succinct encodings: the input lists \(d_i(A)\) for every \(i\) and \(A\subseteq V\setminus\{i\}\), \(n2^{n-1}\) rationals in binary, and the time is polynomial in the length of this list. Use a unit flow on the Boolean lattice from \(\varnothing\) to \(V\), putting player \(i\)'s gain on the edge \((A,A\cup\{i\})\). Path decomposition gives precisely the permutation-lottery mean vectors. A linear program maximizes the minimum mean gain on \(O(n2^n)\) edges. At a zero optimum, separation (or its LP dual) supplies \(\lambda\). Tabulate the closures by repeated additions and recurse at most \(n\) times; entries of every reduced table are original table entries.

\subsection{Feasibility and a zero-score reduction}\label{sec:feas}
Weak feasibility is necessary as \(p\to0\), by summing the strict activation inequalities over each actor's types and taking a subsequential limit of the induced finite order lotteries. For sufficiency, sample an order \(\pi\) from a weak lottery and a uniform integer \(S\) on \(1,\ldots,K\), independently, and give actor \(i\) label \(S+\operatorname{pos}_i(\pi)\) in \(B\). This is the uniform version of the construction of Morris, Oyama and Takahashi \cite[Supplement~B.2.4]{MOT}. All interior labels have nonnegative signed gain (their order mixture is unchanged); the total boundary debit is \(O(1/K)\). For \(K\ge C/r\), assign conditional good-state marginal probabilities covering the bad label debts at gain \(g_-\), add a strictly positive crumb to each label, and put the spare mass on good-only types. The good-state coupling may be independent. This funds a strict serial order, with hidden cost \(h\le \log_2(1/p)+O(1)\) as \(p\to0\). If the lottery is strict, take a two-sided geometric \(S\) of fixed, sufficiently small slope instead (compare the geometric counter in \cite[Appendix~A.1.2]{MOT}). At any label, translation by the finite possible positions changes the geometric weight by a ratio uniformly close to one, so each conditional gain remains positive. The seed then has finite entropy independent of the prior. Truncate the two tails, using the good prior to cover the resulting arbitrarily small debit.

With \(\lambda\) from the boundary step, \emph{every} ordered prefix has nonpositive weighted score. Indeed, take a prefix on \(A\) and append the complement in its relative order under a weakly feasible lottery. Putting all of \(A\) first only raises each complement actor's gain relative to that lottery, so some complement order has nonnegative weighted score. Since full orders have score at most zero, the prefix cannot be positive. A closure prefix, with \(A\subseteq U\) first and only zero-gain \(T_0\) actors added, has score zero. Its next \(T_0\) gains are therefore nonpositive. Complementarities imply that a zero-gain move remains available after another available move and under an expanded \(A\): along the comparison legal prefix it cannot become positive. Hence closure is independent of tie-breaking and monotone in \(A\). The reduced game is supermodular.

If \(C(U)=T_0\), projection of any ordered law with debit \(\varepsilon\) onto the original ranks of \(U\) has debit \(O(\varepsilon)\) in the reduced game. Here and below constants in this classification may depend on the fixed game. To verify this, temporarily move the \(U\) actors ahead while preserving the \(T_0\) order. Every \(T_0\) gain rises weakly, and the expected weighted rise is \(O(\varepsilon)\): the new total is at most zero and the old expected total at least \(-\varepsilon\sum_i\lambda_i\). Next force a fixed legal zero order of \(T_0\) forward, one actor at a time. At each step the already moved actors have gain zero; the next actor has nonnegative gain at its old location by monotonicity, and expected gain \(O(\varepsilon)\), since all others have mean at least \(-\varepsilon\) and the weighted total is nonpositive. Moving it forward makes its gain zero and weakly raises the others' gains. The sum of expected weighted rises is \(O(\varepsilon)\) by the same weighted bound. There are finitely many distinct payoff differences and positive weights on \(T_0\), so all of these moves change any \(T_0\) gain on only \(O(\varepsilon)\) of draws. They finish at a zero order, so the \emph{original} \(T_0\) gains were all zero outside this exception. On a clean draw, an original \(U\) actor whose \(U\)-prefix is \(A\) has no earlier \(T_0\) actor outside \(C(A)\), by monotonicity and legal zero moves. Its reduced gain can only rise. On exceptional draws charge the bounded loss to its original own rank. This bounds the negative part of the reduced signed measure by \(O(\varepsilon)\) without conditioning on the clean event. Projection preserves the hidden product representation and cannot increase either common cost. In particular, the same argument at \(\varepsilon=0\) for any feasible mean lottery shows that a successful closure leaves a weakly feasible reduced game.

Conversely, a bounded-entropy weak order witness on \(U\) lifts. Inductively the witness has countably many deterministic rank tuples given its seed, with finite entropy and weak own-rank gains. Insert available \(T_0\) actors in successive gaps between the \(U\) ranks, completing the closure before each next \(U\) actor; use exterior gaps before the first and after the last. Ranks of \(U\) do not change. The inserted actors have zero realized gains, and the \(U\) signed gains are exactly the reduced ones. Rank tuples remain deterministic given the seed. Beginning from a strict lottery's geometric construction or an empty game, recursively obtain a weak witness of finite entropy. Truncate to finitely many seed outcomes of total probability close to one. Order comparisons on retained outcomes are unchanged, and the introduced negative gain mass is bounded by the removed mass times a fixed constant. Then finance the small debts and strict crumbs in \(G\). Conditional entropy after truncation stays uniformly bounded, for example by retaining mass at least one half. This proves acceptance implies bounded cost; since the labels are conditionally independent given \(Z\), also \(\TC_B=\sum_iI_B(T_i;Z)-I_B(T;Z)\le nH_B(Z)\) stays bounded.

\subsection{Why a failed closure costs one logarithm}
At a failed closure there is no permutation with all weighted prefix sums zero. Otherwise each weighted actor's gain in it is zero; putting all unweighted players first weakly raises those gains and cannot make the total positive, giving a legal zero order contrary to failure. For an ordered law with debit \(\varepsilon\), at each cutoff the expected weighted prefix is at least \(-\varepsilon\sum_i\lambda_i\), but is nonpositive in every draw. Fixed finite payoff gaps imply that the probability of a negative prefix at any cutoff is \(O(\varepsilon)\).

Give each discrete type a disjoint interval, in global order, of length equal to its marginal bad probability divided by the number of actors. Spread the type by independent uniform jitter within the interval. The common rank axis is now \([0,1]\), each marginal has density at most \(n\), and the actual order and all signed gains are preserved. The operation retains product conditional on \(Z\) and does not increase information. For a realized rank tuple let \(D\) be the smallest pair gap. Orders with negative full score have probability \(O(\varepsilon)\), by the terminal cutoff. Every remaining order has a negative \emph{proper} prefix, occupying a rank interval of length at least \(D\). Integrating cutoffs gives \(\E_B D=O(\varepsilon)\), also counting the discarded full-negative orders since \(D\le1\). Previous reductions only multiply the debit by fixed constants.

For a discrete seed atom of probability \(u\), conditional marginals have densities at most \(n/u\); conditional independence and a union bound give \(\Pp(D\le t\mid Z)\le C_n t/u\). Thus \(\E[D\mid Z]\ge c_nu\), implying \(\sum_z u_z^2=O(\varepsilon)\) and \(H_B(Z)\ge\log_2(1/\varepsilon)-O(1)\).

A second argument gives the same leading coefficient for mutual information, even with an arbitrary latent space. Bin the ranks into \(N=\lceil1/\varepsilon\rceil\) equal intervals, giving integers \(R_i\), and let \(E\) select a closest pair, breaking ties deterministically. Its expected bin distance is \(O(1)\) and hence so is the entropy of its signed difference (compare to a two-sided geometric reference). Each \(R_i\) has point masses at most \(n/N\), so the entropy of the first selected coordinate conditional on \(E=e\), of probability \(u_e\), is at least \(\log_2 N-\log_2 n+\log_2 u_e\). Its average is \(\log_2 N-O_n(1)\). On the other hand, conditionally independent coordinates given \(Z\) satisfy
\[
 \E_{Z,E}\TC(R\mid Z,E)\le H(E\mid Z)\le\log_2\binom n2.
\]
This follows by expanding total correlation: \(\sum_iH(R_i\mid Z,E)\le\sum_iH(R_i\mid Z)=H(R\mid Z)\le H(R\mid Z,E)+H(E\mid Z)\). It does not need \(E\) to be a function of the binned ranks. Hence the first selected coordinate's entropy conditional on \(Z,E\) is bounded by the averaged selected pair mutual information given \(Z,E\) plus the entropy of the bin difference, both bounded. Data processing from the full rank tuple gives \(I_B(Z;T)\ge\log_2 N-O(1)\). For total correlation, under the product of the rank marginals, \(\Pp(D\le t)\le C_nt\); the variational bound on relative entropy with test \(-D/\varepsilon\) gives \(\TC_B\ge\log_2(1/\varepsilon)-O(1)\). The uniform-rank construction gives its upper \(O(\log(1/p))\).

In a public branch of positive bad mass use its posterior odds to bound debit, performing the same fixed-game recursion. The bad-state average of posterior odds is at most \(r\). The lower estimates may be clipped at zero at high posterior odds, and convexity of \(\lp(1/x)\) transfers them to the averaged conditional costs. The no-public constructions continue to give the upper estimates. Feasibility is unchanged as well. If no weak lottery exists, compactness gives \(\theta>0\) such that no ordered law has debit below \(g_+\theta\). A branch of positive bad mass whose posterior odds are below \(\theta\) is then infeasible. So all bad mass lies in branches with odds at least \(\theta\), which contradicts the bound \(r\) on their bad-state average once \(r<\theta\). This completes Theorem \ref{thm:classification}.

\subsection{An expansion through every diverging term}\label{sec:expansion}
The leading coefficient need not describe the whole cost to bounded error. In fact a game can require, in addition to a logarithm, a logarithm of the logarithm, and further iterations. A finite sequence of midpoint faces computes every such term. The construction also covers a specified bad-state law \(\nu\) of adopting coalitions. With a prescribed law, replace orders by modes \(\mu=(A,\pi)\) where \(\pi\) orders the active set \(A\), use zero gains for absent actors, and require \(\sum_\pi w_{A,\pi}=\nu(A)\). In addition to a weak lottery of active gains one needs
\[
 \sum_{A\not\ni i} \nu(A)d_i(A)\le0 \quad(i\in V).
\]
Necessity follows by summing inactive types' comparisons, since good-state gains are positive. For sufficiency, give absent actors a pooled bad-only low label and use the shifted-rank experiment with only the active actors in each mode. The low label remains inactive by monotonicity, including ties, and the good state funds the high labels. Thus the two tests characterize feasibility for arbitrarily rare good news. The desired law of adoption in \(G\) in this extension is all-high, not an additional arbitrary target.

\paragraph{Cut paths and the prefix--suffix polytope.}
For full adoption a \emph{mode} is an order \(\pi\) of \(V\); for a prescribed law \(\nu\) it is a pair \(\mu=(A,\pi)\) with \(\pi\) an order of \(A\). Its gain vector \(v(\mu)\in\mathbb R^n\) has coordinate \(d_i(\{j:j\text{ precedes }i\text{ in }\pi\})\) for \(i\in A\) and zero otherwise. A \emph{cut path} is a pair \((\mu,k)\) with \(0\le k\le|A|\): the first \(k\) actors of \(\pi\) are \emph{early} and the others are \emph{late}. Its early gain vector \(g_{\mu k}\) agrees with \(v(\mu)\) on the early actors and is zero elsewhere. The \emph{prefix--suffix polytope} \(P^0\) is the set of nonnegative masses \(y=(y_{\mu k})\) on cut paths with total mass one, with \(\sum_{\pi,k}y_{(A,\pi)k}=\nu(A)\) for every \(A\) when \(\nu\) is prescribed, and with
\[
 \sum_{\mu,k}y_{\mu k}\,g_{\mu k}\ge0,\qquad
 \sum_{\mu,k}y_{\mu k}\bigl(v(\mu)-g_{\mu k}\bigr)\ge0
\]
coordinatewise. We write such a point as \((w,x)\). Here \(w_\mu=\sum_k y_{\mu k}\) are its mode weights, and \(x_{\mu k}=\sum_{k'\ge k}y_{\mu k'}\) is the mass on which the \(k\)th actor of \(\mu\) is early. The \emph{internal gaps} of \(\mu\) are the masses \(y_{\mu k}=x_{\mu k}-x_{\mu,k+1}\) for \(1\le k\le|A|-1\). A gap is \emph{forced} (or \emph{marked}) on a set if it vanishes at every point of the set, and \emph{open} otherwise. A mode is \emph{supported} on a set if some point of the set gives it positive weight. If \(w\) is a weak lottery, the point \((w,w/2)\) lies in \(P^0\) and has all internal gaps zero.

For an actual ordered law with debit \(\varepsilon\) and a cutoff \(t\) on the common rank axis, consider the law of the realized cut path: the mode, together with the number of its actors ranked below \(t\). This law satisfies the displayed inequalities up to \(\varepsilon\) in each coordinate, because the types of an actor below \(t\), and those above \(t\), are sets of its own types. In the constructions we use a point of \(P^0\) as the cut-path law at the central cutoff \(t=1/2\), and we then call it a \emph{midpoint}. A game, or a law \(\nu\), is \emph{rare-feasible} if \(P^0\) is nonempty and, for \(\nu\), the inactive inequalities displayed above also hold. By Theorem~\ref{thm:classification} and the preceding paragraph, this is exactly feasibility for all sufficiently small \(p\). An \emph{aggregate witness} for a face is a point of the face with two properties: it gives positive weight to every mode supported on the face, and its internal gaps are positive except those forced on the face. Averaging finitely many points gives one. In a mode, actors adjacent across a gap of \(E_0\) (defined below) are \emph{glued}; the maximal glued classes are the \emph{blocks} of the mode.

We use \(P^0\) for this exact polytope, and \(M_j\) for the set of internal gaps forced to zero throughout \(P^j\). Put \(M_{-1}=\varnothing\), \(E_j=M_j\setminus M_{j-1}\), and let \(c_j(w)\) be the expected number of those new gaps. Set
\[
 \beta_j=\min_{P^j} c_j,\qquad
 P^{j+1}=P^j\cap\{c_j=\beta_j\}.
\]
Include the last computed coefficient and stop when the face does not shrink. A face fails to shrink exactly when \(c_j\) is constant on \(P^j\). Write \(L_1(x)=\log_2 x\) and \(L_{k+1}(x)=\log_2 L_k(x)\), used here as \(x\to\infty\).

\begin{theorem}[The dependence expansion]
\label{thm:expansion}
For a fixed rare-feasible game the infimum of conditional total correlation for full bad-state adoption, or any fixed rare-feasible \(\nu\), is
\[
 \inf\TC_B=\sum_{j\ge0}\beta_j L_{j+1}(1/p)+O(1).
\]
The finite sum and its coefficients are unchanged by uncharged public disclosure when dependence is measured conditionally. For \(n\) actors there are at most \(n-1\) positive terms, and that bound is sharp for full adoption. All coefficients for full adoption are computable in polynomial time from explicit rational gain tables.
\end{theorem}

\paragraph{Lower bound.}
Let \(\varepsilon=g_+r\), and let \(W_j\) be the projection of \(P^j\) onto order weights. Set \(d_j=\operatorname{dist}(w,W_j)\) for actual weights \(w\), \(D_j=\varepsilon+d_j\), \(u_j=\lp(1/D_j)\). At any cutoff the actual \(w,x\) is \(\varepsilon\)-feasible for \(P^0\); in particular \(d_0=O(\varepsilon)\). Adding the defining equalities \(c_k=\beta_k\) for \(k<j\) makes it \(O(D_j)\)-feasible for \(P^j\), since those are linear in \(w\) and hold on \(W_j\). Fixed finite LP duality bounds every \(E_j\) gap by \(O(D_j)\) at every cutoff (maximize that gap over the polytope; its exact optimum is zero). Conditional on its order the disagreement is \(O(D_j/w_\mu)\). All marked adjacent edges within an order form a forest. The rank-pair entropy bound, forest inequality, and conditioning on a finite order give
\[
 \TC_B\ge \sum_j c_j(w)u_j-O(1).
\]
For a public signal, fix one gap at a time and choose a nearly maximizing threshold in each branch. The bad-state average of those branch-specific cutoff variables has the pooled \(w\), preserves \(\nu\) if specified, and is \(O(\varepsilon)\)-feasible for the two signed gain tests. Therefore the \emph{average} straddle bound is still \(O(D_j)\). Convex perspective Jensen for \(w_\mu\lp(w_\mu/D)\) gives the same summed lower bound after conditioning on public branches. This argument does not require them individually to implement \(\nu\).

When a face shrinks, the fixed polyhedral error bound for adding \(c_j=\beta_j\) on \(W_j\) gives
\[
 c_j(w)\ge\beta_j+a d_{j+1}-C d_j,\qquad a>0 .
\]
For clarity, project \(w\) to \(W_j\), bound the distance from this projection to \(W_{j+1}\) by a constant times its objective excess using the linear inequalities defining a polytope, and apply the triangle inequality. At a stable final step only the \(-C d_j\) error is needed. Since \(d_j u_j\) is bounded, the lower bound is at least \(\sum_j\beta_j u_j+a\sum_{j<{\rm last}} z_j-O(1)\) with \(z_j=D_{j+1}u_j\). Now \(u_{j+1}\ge\lp(u_j)-\lp(z_j)\); the convention at \(u_j=0\) is by continuity. The clipped logarithm is Lipschitz, so iterating this inequality a fixed number of times shows that \(u_j\) is at least \(L_{j+1}(1/p)\) minus \(O(1)+C'\sum_{k<j}\lp(z_k)\). Finally \(az-C''\lp(z)\) has a finite minimum. This proves the full lower expansion.

\paragraph{Upper bound.}
Let \(P^J\) be the last face, so that \(c_J\) is constant on it, and fix an aggregate witness \(y^j\) of each face \(P^j\), \(j\le J\). Put \(\eta_j=1/L_{j+1}(1/p)\) for \(j\le J\) and
\[
 y=\sum_{j<J}\eta_j\,y^j+\Bigl(1-\sum_{j<J}\eta_j\Bigr)y^J ,
\]
which is a point of \(P^0\) once \(\sum_{j<J}\eta_j\le1/2\); it keeps the prescribed mode totals. Let \(w\) be its mode weights. Then \(c_j(w)=\beta_j+O(\eta_j)\) for every \(j\le J\). Indeed the witnesses \(y^k\) with \(k>j\) lie in \(P^{j+1}\), where \(c_j=\beta_j\), and \(c_J=\beta_J\) on all of \(P^J\); the witness \(y^j\) and those of the shallower faces have weights \(\eta_k\le\eta_j\), and \(0\le c_j\le n\).

For a gap \(e=(\mu,k)\) of a mode of positive weight write \(\delta_e=y_{\mu k}/w_\mu\) for its \emph{relative separation}. A gap in \(E_0\) has \(\delta_e=0\). A gap in \(E_j\) with \(1\le j\le J\) belongs to a mode supported on \(P^{j-1}\) (all gaps of other modes are forced on \(P^{j-1}\)) and is open on \(P^{j-1}\), so \(y^{j-1}\) gives it positive mass and \(\delta_e\ge c\,\eta_{j-1}\), where \(c>0\) is the smallest positive internal gap of the fixed witnesses. A gap forced on no face is opened by \(y^J\), so \(\delta_e\ge c/2\). Now replace \(y\) by the midpoint of \(y\) and \((w,w/2)\): the mode weights stay \(w\), the relative separations become \(\delta'_e=\delta_e/2\), and \(\xi_{\mu k}=x_{\mu k}/w_\mu\) lies in \([1/4,3/4]\).

Conditional on the mode \(\mu\), the actor in position \(k\) of \(\mu\) receives a rank in \([0,1]\) with the piecewise-linear conditional CDF \(F_{\mu k}\) that is linear on \([0,1/2]\) and on \([1/2,1]\), with \(F_{\mu k}(0)=0\), \(F_{\mu k}(1/2)=\xi_{\mu k}\) and \(F_{\mu k}(1)=1\); its slopes lie in \([1/2,3/2]\). The law of the realized cut path at the central cutoff is then \(y\): it is the midpoint of the construction. For consecutive positions \(k,k+1\) with gap \(e\),
\[
 F_{\mu k}(t)-F_{\mu,k+1}(t)=2\delta'_e\min(t,1-t)\ge\tfrac43\,\delta'_e\min\bigl(F_{\mu k}(t),1-F_{\mu k}(t)\bigr),
\]
because \(F_{\mu k}(t)\le3t/2\) and \(1-F_{\mu k}(t)\le3(1-t)/2\). Glue \(E_0\) gaps: glued actors have the same CDF, since their gap vanishes on all of \(P^0\). They receive one common quantile, so they tie on the continuous axis and are ordered by the position offsets introduced below. Different blocks \(b\) receive quantiles \(U_b\), and each actor of \(b\) the rank \(F_b^{-1}(U_b)\).

The quantiles are drawn as follows. Draw a dyadic band \([2^{-m-1},2^{-m}]\) with \(m\ge1\), or its mirror \([1-2^{-m},1-2^{-m-1}]\), with probability its length. Its entropy is bounded, and its width is at most \(\min(u,1-u)\) at each of its points. For each pair of adjacent blocks of \(\mu\), with gap \(e\) between them, put \(k_e=\lceil\log_2(3/(2\delta'_e))\rceil\). At each digit level \(d\ge1\), draw one fair bit for each connected component of the path of blocks joined by the edges with \(k_e\ge d\), independently across components and levels, and let \(U_b\) be the point of the band whose relative binary digits are those of block \(b\). Each \(U_b\) is uniform on \([0,1]\), so each actor's rank has the CDF \(F_{\mu k}\). Adjacent blocks \(a\) before \(b\) share their first \(k_e\) digits, so \(|U_a-U_b|\le2^{-k_e}\min(U_a,1-U_a)\le\frac23\delta'_e\min(U_a,1-U_a)\). With \(t=F_a^{-1}(U_a)\) the display gives \(F_b(t)\le U_a-\frac43\delta'_e\min(U_a,1-U_a)<U_b\), hence \(F_b^{-1}(U_b)>t\). The ranks therefore respect the order of the mode exactly, with ties only inside blocks.

Fix an even integer \(K\) and give an active actor \(i\) the label \(T_i=\lceil KR_i\rceil+\operatorname{pos}_i(\mu)\), where \(R_i\) is its rank and \(\operatorname{pos}_i(\mu)\) its position in \(\mu\); inactive actors receive the pooled bad-only low label described at the beginning of this subsection. Labels strictly increase along \(\mu\). The bad-state signed gain mass of actor \(i\) at label \(\ell\) is
\[
 \sum_\mu w_\mu v_i(\mu)\,\Pp\bigl(\lceil KR_i\rceil=\ell-\operatorname{pos}_i(\mu)\bigm|\mu\bigr).
\]
A bin inside \([0,1/2]\) has conditional probability \(2\xi_{\mu k}/K\), and a bin inside \([1/2,1]\) has \(2(1-\xi_{\mu k})/K\). For \(n<\ell\le K/2\) the mass is therefore \(2/K\) times the \(i\)th coordinate of \(\sum_{\mu,k}y_{\mu k}g_{\mu k}\), and for \(K/2+n<\ell\le K\) it is \(2/K\) times that of the late sum; both are nonnegative. The remaining at most \(3n\) labels have absolute mass at most \(3\max|d|/(2K)\) each. The negative mass is therefore \(O(1/K)\) per actor. With \(K\asymp1/p\), the good state pays the deficits with strict crumbs, as in Section~\ref{sec:feas}, and the labels switch to high in increasing order in the least equilibrium; the pooled low label stays low by the inactive inequality, ties included. The law of the labels is finite; the continuous ranks are only a sampling representation.

It remains to count dependence. Given \(\mu\) and the band, the digits of different levels are independent, and at each level the number of blocks minus the number of components is the number of edges sharing that level. So the block quantiles have total correlation \(\sum_e k_e\), the sum over adjacent blocks. Actors of one block share their bin, and \(\TC\) does not increase under coordinatewise maps, so the conditional total correlation of the labels is at most \(\sum_ek_e\) plus \(\log_2K\) for each \(E_0\) gap of \(\mu\). Conditioning on \(\mu\) and the band changes total correlation by at most \(n\) times their entropy, which is bounded. Finally \(k_e\le\log_2(1/\delta'_e)+2\), which is at most \(L_{j+1}(1/p)+O(1)\) for a gap in \(E_j\), \(j\ge1\), since \(\log_2(1/\eta_{j-1})=L_{j+1}(1/p)\), and \(O(1)\) for a gap forced on no face; and \(\log_2K=L_1(1/p)+O(1)\). Averaging over modes,
\[
 \TC_B\le\sum_{j\le J}c_j(w)\,L_{j+1}(1/p)+O(1)=\sum_{j\le J}\beta_jL_{j+1}(1/p)+O(1),
\]
since \(\eta_jL_{j+1}(1/p)=1\). This gives the stated upper expansion.

\subsection{Why the depth is finite, and why it can be large}\label{sec:depth}
For a face \(P^j\), let \(S\) be its supported orders and \(N_0\) the actors whose full mean gain is always zero on it. For a cutoff path \((\pi,k)\) let \(g_{\pi k}\) denote the vector of early gains, with zero for late actors. Form the cone
\[
 {\cal C}=\operatorname{cone}\{g_{\pi k}:\pi\in S,\ 0\le k\le n\}
 +\operatorname{span}\{v(\pi):\pi\in S\}
 +\operatorname{span}\{e_i:i\notin N_0\},
\]
where \(e_i\) is the coordinate unit vector. A supported order's gap is unforced exactly when its early gain belongs to the lineality space \({\cal C}\cap(-{\cal C})\). For necessity, in a witness with positive target mass early gains must be zero on \(N_0\), and solving that equality for the target vector gives its negative in the cone. For sufficiency take feasible order weights positive on all \(S\), with strictly positive total mean at every actor outside \(N_0\), by averaging witnesses. Split half of each order at each endpoint cutoff. Use a conic representation of the negative target vector to add small masses at the target and the other indicated cuts. Transfers between endpoint cuts on each order implement any span-of-full-gains term without changing its weight. A sufficiently small move clears the tight rows and stays strict on the others. Thus the new midpoint remains in the face.

Supports shrink and \(N_0\) grows, so the cones and lineality spaces are nested. A stage with a positive cost from a genuinely new gap on a supported order entails a strict decrease of lineality dimension from the preceding face. If no supported new gap exists the recursion is stable. If the initial lineality fills \(\mathbb R^n\), all supported gaps are open and the recursion stops at zero. At any positive stage lineality is nonzero: it contains all supported full gain vectors, and if these are all zero then every corresponding prefix vector is zero and all those gaps are open. Thus at most \(n-1\) stages have a positive coefficient. The argument uses only gain vectors in \(\mathbb R^n\), so it applies verbatim to modes \((A,\pi)\).

\paragraph{Sharp examples.}
For \(n\ge2\) use the following bad gains. Actor 1 receives \(-1\) unless last, then \(+1\). For \(2\le i<n\), actor \(i\) receives \(+2\) if \(i-1\) precedes it and \(-2\) otherwise. Actor \(n\) receives \(-2\) if first, \(+2\) otherwise (for \(n=2\) this is exactly the predecessor rule). These gains are monotone. All good gains may be one.

The weighted sum \(2v_1+v_2\) is nonpositive in every order. In a weak order lottery, the only supported orientations are forward (\(1\) before \(2\), actor 1 not last) and backward (\(1\) last), with probability \(1/2\) each. Their first two gain coordinates are opposite. Since their total means are zero, the two prefix-suffix rows force matching early masses for actors 1 and 2 across orientations. Reversed relative order then makes every gap between them forced. At least one gap is counted per order, and one is achieved by placing them contiguously.

Inductively suppose the current optimal face has core \(K=\{1,\ldots,k\}\) contiguous, ascending forward and descending at the end backward. The next actor \(k+1<n\) receives \(-2\) backward since its predecessor lies in the end core. If \(k+1=n\), it is the first actor backward and also receives \(-2\). Weak feasibility and equal orientation weights force \(+2\) forward and hence this actor is after the core. The enlarged core has opposite nonzero gain vectors in the two orientations and exactly reversed relative order. Equal early masses for each tight core actor force every gap separating the enlarged core. Since the old core was contiguous, at least one new gap is counted, and exactly one if the enlarged core is contiguous.

No other gaps are forced on these faces. To see this, put a small positive mass on any proposed legal order and a cutoff not splitting the current enforced enlarged core \(\{1,\ldots,k+1\}\). Pair it with equal mass of an opposite-orientation order whose core is entirely on the same side of the cutoff. For donor orders use \(1,\ldots,n\) and \(k+1,k+2,\ldots,n,k,\ldots,1\). Their core vectors are opposite and each auxiliary actor above \(k+1\) gains \(+2\). Put the donor at an endpoint cutoff. If the other side needs extra positive auxiliary gains, add both donors at that side's endpoint with equal masses; normalize. The core still balances exactly on each side and all auxiliary rows can be made nonnegative. This certifies every proposed non-splitting cut. For the initial pair the same construction uses \(k=1\). At each optimum a contiguous enlarged core is supported: use the forward order and the backward order \(k+2,\ldots,n,k+1,\ldots,1\), with equal weights (use the full reverse at the last step); the core balances and every auxiliary actor has nonnegative mean. Hence each \(\beta_j=1\) for \(0\le j\le n-2\), with no further term. The resulting optimal dependence cost is \(L_1(1/p)+\cdots+L_{n-1}(1/p)+O(1)\).

\subsection{Computing the coefficients}\label{sec:computing}
Here are details of the polynomial algorithm for explicit rational tables in the full-adoption case. Represent a cutoff path as a path on a two-layer Boolean lattice, permitted to switch once at the cutoff. The early and late payoff constraints are linear in the corresponding edge flows. Prior optimal-face constraints are local charges on horizontal edges entering internal prefix nodes. An arc is live if it has positive mass in some feasible flow, found by one LP per arc. Averaging feasible witnesses makes all live arcs jointly positive. A particular cutoff path is attainable if and only if all its arcs are live: peel a sufficiently small mass along that path, decompose the residual flow, then put back the selected path without changing aggregate constraints.

To make the next objective local, annotate the nodes. For an order \(\pi\) and a prefix of it, the annotation records, for each earlier stage \(j'\), whether all early arcs of the prefix were live at stage \(j'\) and whether all late arcs of the remaining suffix were live at stage \(j'\). It depends on the order and the prefix only, not on the layer in which the path runs, and it uses only the liveness found at earlier stages, so the definition is well founded. The early bits are propagated forward by conjunction and the late bits backward by conjunction; they are fixed to one at the start and at the end, respectively, and an arc joins two annotated nodes only if their annotations agree with the liveness of the arcs between them. So labels are unique for a fixed order, and the annotated paths are in bijection with the cut paths. A cutoff is allowed at stage \(j'\) exactly when both bits at its prefix and its vertical switch arc are live at stage \(j'\). Charge a newly forced gap by the difference between the previous and current allowed indicators, on the arc entering the node of its prefix. Every cut path of \(\pi\) passes that node once, in one of the layers, so each cut path of \(\pi\) carries the number of gaps of \(\pi\) that are new at this stage, whatever its own cutoff, and the objective \(c_j\) is linear in the arc flows. As the faces shrink, each later live arc projects to an earlier live arc in its corresponding layer. Hence each actor-path prefix's histories of early and late liveness bits are nested, and two thresholds encode all past bits. At stage \(j\) there are \(O((j+1)^2 2^n)\) annotated vertices and polynomially many transitions. Thus the number and size of the LPs are polynomial over at most \(n+1\) stages: a stage that shrinks the face has a new forced gap on a supported order, so by the lineality argument of the preceding subsection the lineality dimension drops. Coefficient encodings stay polynomial: every optimum is attained at a vertex of the original cut-path simplex with the \(2n\) signed payoff rows, since later sets are nested exposed faces. Such vertices use at most \(2n+1\) original paths with polynomial-bit rational weights.

This does not give polynomial time for succinct payoff circuits. For example, deciding whether the leading coefficient is zero is NP-hard even on promised weakly feasible instances. Given a graph on \(N\) vertices and threshold \(1\le l<N\), add a gate. A vertex gains \(-l\) before the gate and \(N-l\) after; the gate gains zero if the after-set is independent or has size at most \(l\), and \(-1\) otherwise. These are monotone gain circuits. Uniformly random after-sets of size \(l\) certify feasibility. If no larger independent set exists, every weak lottery puts exactly \(l\) vertices after the gate and gives each vertex mean zero. At every proper nonempty prefix the sum of vertex gains is strictly negative, so all \(N\) gaps are forced. If there is a larger independent set, put small probability on it and use a mixture of size-\(l\) after-sets to equalize all vertices' after probabilities strictly above \(l/N\). The compensating marginals lie in the hypersimplex for small enough probability. The gate still has zero gain; all other rows are strict, so every used midpoint can perturb around \(w/2\) to open every gap. The coefficient is zero. Thus an explicit table and a short monotone representation have different computational implications.

\section{The joint frontier for submodular costs}\label{sec:joint}
We now let payoffs vary with the prior. In \(B\) let \(d_i(A)=\phi(A)-\phi(A\cup\{i\})\) for a bounded submodular \(\phi\) with \(\phi(\varnothing)=0\). We cover either globally balanced nonnegative \(\phi\) with \(\phi(V)=0\) and interactive \(G\), or arbitrary such submodular \(\phi\) and constant positive \(G\) gains \(g_i\). We restrict this section to exact full bad-state adoption. Uniform constants may depend on \(n\), the raw cost bound and the good gain bounds.

\paragraph{Cut inputs.}
In the balanced model use \(\phi\) as one block, with scale \(P_0=r\). In the general constant-good model set \(b_i=r g_i\) and
\[
 \rho(A)=b(A)-\phi(V)+\phi(V\setminus A).
\]
The strict feasibility test is \(\rho(A)>0\) for nonempty \(A\), as proved in the companion text \cite{AtCorr}; for these payoffs it is the strict sequential obedience condition of Morris, Oyama and Takahashi in potential form \cite[Proposition~A.2 and Theorem~A.1]{MOT}. Partition actors by principal slack: successively select a maximal minimizer of \([\rho(S\cup C)-\rho(S)]/|C|\) among nonempty \(C\) outside the selected prefix \(S\). Denote the blocks \(C_j\), increasing levels \(s_j>0\), and prefix \(S_j=\bigcup_{k\le j}C_k\). Write \(s_i=s_j\) on \(C_j\), \(c=b-s\), and use the local residual
\[
 \psi_j(A)=\phi((V\setminus S_j)\cup A)-c((V\setminus S_j)\cup A),
 \qquad A\subseteq C_j,\qquad P_j=r+s_j.
\]
The residual is nonnegative submodular with endpoints zero: \(c(A)\le\phi(A)\) for all \(A\), with equality on complements of tight prefixes. These properties follow by applying submodularity to the minimizing chain \cite{AtCorr}; in particular \(s(A)\le\rho(A)\) and \(s(S_j)=\rho(S_j)\). Blocks are placed in descending \(s_j\) order.

Within each block with residual \(\psi\) and scale \(P\), define
\[
 \lambda_{ij}=\min_{A:\,|\{i,j\}\cap A|=1}\psi(A),
 \quad L_{ij}=\lp(\lambda_{ij}/P),\quad
 \ell_i=\max_{j}L_{ij}.
\]
Here \(\lp(x)=\max\{0,\log_2 x\}\), \(\lp(0)=0\), and a singleton has \(\ell_i=0\). Let \(F\) be the sum of maximum spanning forest weights \(L_{ij}\) in the separate blocks, \(M_*=\max_i\ell_i\), and \(A_*=\sum_i\ell_i-F\).

\begin{theorem}[Joint entropy frontier]
\label{thm:joint}
Every feasible experiment has
\[
 h\ge M_*-O(1),\qquad
 \TC_B\ge \max\{F,\ \textstyle\sum_i\ell_i-h\}-O(1).
\]
For every \(h_0\in[M_*,A_*]\) there is a finite experiment with \(h=h_0+O(1)\) and \(\TC_B=\sum_i\ell_i-h_0+O(1)\). In particular the plateau \(F+O(1)\) is attained for seed budget \(A_*+O(1)\). The same construction matches these claims for \(H_B(Z)\) and \(I_B(Z;T)\) simultaneously. The lower bound survives free public disclosure with both costs conditional on it. The upper bound requires no public signal.
\end{theorem}

As an example, take two strong pair-links of weight 1 connected by a bridge \(r^\beta\), \(0<\beta<1\), in a balanced four-actor network. Writing \(L=\log_2(1/r)\), the pair prices imply \(M_*=L+O(1)\), \(A_*=(1+\beta)L+O(1)\), and \(F=(3-\beta)L+O(1)\). At the smallest seed budget the messages carry \(3L+O(1)\) total dependence. The extra \(\beta L\) seed bits reduce it to \((3-\beta)L+O(1)\), although the four actors remain in a single connected component.

\subsection{Converse}
The prefix-straddle bound of the forest method \cite{AtCorr} is useful pair by pair. For balanced \(\phi\), the sum of realized bad prefix costs is \(\phi(A)\); expected cost is at most \(r n g_+\). Thus a pair crossing any cutoff has probability at most \(r n g_+/\lambda_{ij}\). In the signed model use the global principal partition. At a prefix in a block \(C_j\), move lower-level actors \(L=S_{j-1}\) to the end by adjacent swaps. The total increase in all other actors' costs equals the drop in the summed cost of \(L\), whose new cost is \(c(L)=\phi(V)-\phi(V\setminus L)\). Thus expected leakage is at most \(b(L)-c(L)=s(L)\le n s_j\). Moving higher-level actors first only decreases costs in \(C_j\). Subtracting \(c\), the expected prefix residual cost is bounded by \(b(C_j)+s(L)+n s_j=O(P_j)\). Conditional on a public branch use the same global partition and the actual branch expected leakage, which is nonnegative and averages to at most \(s(L)\). The branch funding term averages to at most \(b(C_j)\) under \(B\).

A rank pair with cutoff disagreement bound \(\delta\) has \(I_B(T_i;T_j)\ge\lp(1/\delta)-O(1)\). To see this, its marginal CDFs differ by at most \(\delta\), each rank atom is at most \(2\delta\) by the cut just before and just after (ranks are globally serialized), and summing CDF jumps against the straddle probabilities bounds the expected CDF-distance by \(O(\delta)\). Jitter the atoms locally to uniforms in their respective CDF intervals; the resulting uniforms differ in expected distance by \(O(\delta)\). Binning at scale \(\delta\) gives uniform marginals and bounded entropy of the difference, so local data processing yields the bound. Thus for each pair \(I_B(T_i;T_j)\ge L_{ij}-O(1)\). Jensen's inequality for \(x\mapsto\lp(\lambda/x)\) gives the same average pair bounds across public branches. A fixed forest adds its edge mutual informations as a lower bound on total correlation, by the entropy chain rule applied to rooted trees.

Finally conditional product given \(Z\) implies
\[
 \TC_B(T)=\sum_i I_B(T_i;Z)-I_B(T;Z),\qquad
 I_B(T_i;Z)\ge I_B(T_i;T_j).
\]
Use fixed maximizing neighbors and \(I_B(T;Z)\le h\). These relations also hold and add in conditional averages given public disclosure. This proves both linear bounds and the seed floor.

\subsection{Recursive orders and reversible labels}
We give implementation details to explain why a lower seed budget is achievable without violating incentives. We use the recursive split construction of \cite{AtCorr}. In a normalized nonnegative residual \(\psi\), recursively split at a minimum proper nonempty directed cut \(A\) of cost \(m=\psi(A)\), with complement \(D\) of cost \(m'=\psi(D)\ge m\). Put \(D\) first with probability \(t=m/(m+m')\) (zero if both vanish), otherwise \(A\) first. Use independent order draws at nodes. The averaged child costs are
\[
 \psi_A(S)=(1-t)\psi(S)+t[\psi(D\cup S)-m'],\qquad
 \psi_D(T)=(1-t)[\psi(A\cup T)-m]+t\psi(T).
\]
They are submodular and zero at endpoints. By submodularity the cross interaction of any two subsets on opposite sides is between 0 and \(m+m'\); hence \(\psi(S)-m\le\psi_A(S)\le\psi(S)\) and \(\psi(A\cup T)-m\le\psi_D(T)\le\psi(A\cup T)\). Both children remain nonnegative, by minimality of \(m\). At an actor's local ordering context, the difference between its two possible marginal costs is at most \(m+m'\), by telescoping the nonnegative cross interactions. Its deviation from its averaged child marginal is centered over this node's order coin given the other coins, with conditional absolute mean at most \(2m\). Sum the deviations on the actor's path to recover its centered bad cost.

For a pair remaining in a child, its minimum separating cost changes by at most \(m\). One direction follows from the displayed child bounds, using a parent cut; the other by projecting an optimal parent cut \(Q\) to \(Q\cap A\) or \(Q\cup A\) and using \(\psi(Q\cap A)+\psi(Q\cup A)\le\psi(Q)+m\). At its separating node the pair's current cost equals that node's minimum \(m\). If \(u_C\) is the running maximum of the cut costs along the path to node \(C\), then for every pair separated there \(\lambda_{ij}/n\le u_C\le 2^n\lambda_{ij}\). Indeed the cumulative perturbation in a pair cost is at most the sum of ancestral minima, and adding the current minimum increases this bound by at most the original pair cost plus the previous bound. This gives the comparison by induction. Zero costs are allowed.

Give each internal node \(C\) precision \(e_C=\lceil\lp(u_C/P)\rceil+c_0\), with constant padding \(c_0\); depths have weakly increasing precision. Its parent precision is zero at the root. Each node contributes fresh positions \(e_{\rm parent}+1,\ldots,e_C\) to the actor paths it contains. Leaf precision \(e_i\) is its parent's precision, and \(M=\max_i e_i\), taking zero for singleton blocks. Build numeric labels on the integer interval scale \(2^M\): position \(k\) carries weight \(2^{M-k}\). The label is the actor's prefix of keys (zero below its precision), plus integer order offsets. At a node of depth \(d\), shift the later child by \(B_d\,2^{M-e_C}\), with \(B_d=4^{n-d+1}\), and continue down the tree. Both actors agree in all keys through their separating node, so that node's order offset dominates the finer digits and lower offsets. The signal order therefore matches the sampled recursive order. Across principal blocks fix the prescribed block order independently of key values. Conditional on the coins, each actor decodes its prefix after subtracting known offsets.

\subsection{Reuse, funding, and entropy}
At a given digit position, the sets receiving fresh digits are disjoint nodes of the forest hierarchy. Use one shared key among all these holders or split them into groups with independent keys. Distinct positions have independent keys (conditionally on a carry, below). An actor sees at most one key per position, so this reuse does not affect any own-key law. If \(U_*\) is the number of distinct used keys, every integer from \(M\) up to \(A=\sum_C(e_C-e_{\rm parent})\) is possible: start with one key per used position and detach occurrences one by one. Counting accumulations down the binary trees gives
\[
 \sum_i e_i-A=\sum_{C\ {\rm internal}}e_C .
\]
Each split contributes once to the maximum forest at its running scale, as those scales increase along descendant paths. The fixed-factor pair comparison above gives \(\sum_{C\ {\rm internal}}e_C=F+O(1)\), \(e_i=\ell_i+O(1)\), \(M=M_*+O(1)\), and \(A=A_*+O(1)\).

For balanced costs, use fair independent keys across groups. In checking a node's signed debit for an actor, condition on the other order coins and that actor's finer digits. The prefix through \(e_C\) is uniform on the coarse grid and remains independent of the node coin and own finer digits. Subtract the reference own-label distribution with the node's order offset removed, retaining all the finer digits and other order offsets. Centering over the node coin gives zero signed reference mass. The TV of the translated coarse uniforms is \(O_n(2^{-e_C})\), so the integrated signed debit for this node is \(O_n(m2^{-e_C})\le O_n(P2^{-c_0})\). Summing over the finitely many nodes and choosing padding large enough leaves strict good-state funding for every actor.

For signed costs near a strict boundary, integrated cancellation alone is insufficient: there may be almost no slack for any extra debit from a negative label. Instead use a smooth version of the same sharing scheme. Write \(D_*=2^M\). Draw one common carry \(Q=\lfloor Y/D_*\rfloor\), where the integer \(Y\) has mass proportional to \(\exp(-|y|/D_*)\). Conditional on \(Q\), its binary digits within the carry cell are independent and their odds at position \(k\) are \(\exp(-2^{-k})\) for a nonnegative cell and \(\exp(2^{-k})\) for a negative cell. Generate each key group at that position with this bias, independently conditional on \(Q\), and use bare label \(QD_*+\) the actor's prefix. Then each actor's bare law is exactly \(Y\) coarsened to its own lattice. The law changes under an on-lattice translation of length \(d\) by a likelihood ratio between \(\exp(-|d|/D_*)\) and \(\exp(|d|/D_*)\). This holds including the seam at zero, by summing the same likelihood inequality over each cell.

All coin offsets are independent of the bare law. Remove a node's offset to get a signed reference of conditional mean zero given the other order coins. The remaining and actual shifts lie on the own-label lattice, with total magnitudes \(O_n(D_*2^{-c_0})\). The likelihood ratio bounds therefore compare reference and actual masses with the unshifted mass within constant factors. The difference due to the one node is \(O_n(2^{-e_C})\) relative to own label probability. Multiply by the conditional absolute deviation bound \(2m\), sum over nodes, and choose \(c_0\) large. The actual conditional cost at every bad label then differs from \(c_i=b_i-s_j\) by at most \(\eta(r+s_j)\) for any desired fixed \(\eta>0\). If \(s_j<g_- r/2\), choose \(\eta\) to preserve positivity of all label costs, so \emph{total positive} cost remains exactly \(c_i<b_i\). Otherwise choose \(\eta\) so the error is at most \(s_j/2\), leaving strict funding again. Truncate the common carry only after obtaining these integrated strict margins. The loss in the signed label measures is at most a payoff bound times the removed tail, and the support becomes finite. The carry is geometric at a fixed scale, so its entropy is bounded even with this near-binding truncation. Finance the debits with good masses and strict crumbs as before. The recursion order then really activates the finite labels in the least equilibrium.

With fair keys the seed consists of the \(U_*\) keys and finitely many order coins. For biased keys include the carry; the entropy loss of a key at position \(k\) relative to one fair bit is \(O(4^{-k})\). There are at most \(n\) keys at each position. Thus in both cases seed entropy is \(U_*+O(1)\), and joint label entropy is at least \(U_*-O(1)\) by conditional decoding of all used keys. Truncation of the carry changes neither this decoding nor the stated uniform bias bound. Conditional on the carry each actor has support on a grid with \(O_n(2^{e_i})\) points, so its entropy is at most \(e_i+O(1)\); the same support bound needs no conditioning in the fair case. The bad labels are deterministic given the seed, so \(I_B(Z;T)=H_B(T)=U_*+O(1)\). This gives \(\TC_B\le\sum_i e_i-U_*+O(1)\), matching the converse for the specified budget. It proves Theorem \ref{thm:joint}.

\section{Joint leading costs for a prescribed outcome law}\label{sec:generaljoint}
The submodular frontier is sharp up to bounded error and uniform in the game. For a fixed, possibly nonpotential game and a prescribed rare-feasible \(\nu\), the midpoint program also determines the \emph{joint leading} frontier. In this section use only the globally forced gaps \(E_0\) in the \(\nu\)-constrained program. In each mode \(\mu=(A,\pi)\), glue actors across these gaps. Let \(a_\mu\) be the number of actors in the resulting blocks of size at least two, and \(b_\mu\) the number of those blocks. Thus \(a_\mu-b_\mu\) is its forced-gap count. Put \(L=\log_2(1/p)\).

\begin{theorem}[General joint leading region]
\label{thm:generaljoint}
Take all weakly feasible mode lotteries \(w\) with the prescribed \(\nu\). For each choose numbers \(s_\mu\) satisfying
\[
 w_\mu\mathbf1_{\{b_\mu>0\}}\le s_\mu\le w_\mu b_\mu .
\]
The joint region of leading coefficients, for either hidden cost and observed total correlation, is the upper closure of
\[
 \left(\sum_\mu s_\mu,\quad
 \sum_\mu(a_\mu w_\mu-s_\mu)\right).
\]
More precisely, every attainable pair lies componentwise above this region scaled by \(L\), up to a bounded downward error, and each point is attainable to upward error \(O(1+\log L)\). The region is unchanged by free public disclosure when charging the two conditional costs. The good-state outcome in the construction is all-high.
\end{theorem}

\paragraph{Converse.}
For each marked actor choose one forced adjacent edge in its glued block. The resulting pair mutual information conditional on the mode, averaged with its probability, is at least \(w_\mu L-O(1)\). This is the same cutoff and perspective argument as in Theorem \ref{thm:expansion}, restricted to \(E_0\). Conditioning on the mode can create some dependence even given a product seed, but the average conditional total correlation given \(Z,\mu\) is at most \(H(\mu\mid Z)\), a fixed finite bound. Hence in a marked mode the averaged residual pair mutual informations given the seed cost only \(O(1)\) over all modes and public branches. Use
\[
 I(T_i;Z\mid\mu)\ge I(T_i;T_j\mid\mu)-I(T_i;T_j\mid Z,\mu)
\]
for the chosen neighbor of each marked actor. Also \(I(Z;T\mid\mu)\) is at least any one such actor's information. The conditional entropy identity (subtracting the residual \(\TC(T\mid Z,\mu)\) from the left side) yields the mode lower bound \(a_\mu w_\mu L-h_\mu-O(1)\), where \(h_\mu=w_\mu I(Z;T\mid\mu)\). The marked forest separately gives \((a_\mu-b_\mu)w_\mu L-O(1)\). Both arguments hold for mode contributions averaged over public branches: the forced-gap LP and perspective use pooled \(\nu\), and the conditional latent-dependence penalty is at most \(H(\mu\mid Z,P)\). The sum of \(h_\mu\) is no larger than the total informative hidden cost because the mode is a function of the joint labels and any public branch. It is also no larger than the seed entropy cost. Clip \(h_\mu/L\) to the displayed interval: the lower-clip adjustment is at most \(O(1/L)\), and the upper clip simply selects the already valid forest bound. An \(O(p)\) perturbation to exact feasible mode weights, by the fixed LP error bound, costs at most \(O(1)\) bits. Finally removing mode conditioning changes total correlation by at most a fixed multiple of \(H(\mu)\). This proves the region lower bound.

\paragraph{Construction.}
Use a midpoint witness with mass \(1/L\) on a fixed witness opening all nonforced gaps, and the rest on the desired mode lottery paired with \(x=w/2\). The perturbation preserves \(\nu\) exactly; it changes the mode weights by \(O(1/L)\), and we keep the group-count ratio \(s_\mu/w_\mu\) of each target mode and use one group in the other marked modes, which changes both coordinates by \(O(1)\). Mix the midpoint halfway toward \(w/2\) and build from it the piecewise-linear conditional CDFs of the upper bound of Theorem~\ref{thm:expansion}. Glued actors share one CDF. Adjacent blocks \(a\) before \(b\) of a mode that are not glued satisfy \(F_b(t)\le F_a(t)-c\min(F_a(t),1-F_a(t))/L\) for all \(t\), for a constant \(c>0\), since their relative separation is at least of order \(1/L\). Draw a common \emph{cell} in two steps. First draw a dyadic band \([2^{-m-1},2^{-m}]\) with \(m\ge1\), or its mirror \([1-2^{-m},1-2^{-m-1}]\), with probability its length. Then draw one of \(N=\lceil 4L/c\rceil\) equal subintervals of the band, uniformly. The cell has entropy \(\log_2L+O(1)\). Its width is at most \(c\min(u,1-u)/(4L)\) at each of its points. A point drawn uniformly from a cell drawn this way is uniform on \([0,1]\). Now let adjacent non-glued blocks \(a\) before \(b\) take quantiles \(U_a,U_b\) in the same cell, and put \(t=F_a^{-1}(U_a)\). Then \(F_b(t)\le U_a-c\min(U_a,1-U_a)/L<U_b\), so \(F_b^{-1}(U_b)>t\). Hence ranks drawn in one cell respect the order of the mode. Within a mode and cell, let singleton clocks be sampled privately and independently. Among the \(b_\mu\) marked blocks, share a single clock quantile across any chosen group of blocks; different groups have independent keys. Each actor still gets the prescribed rank marginal and order, since all the quantiles lie within the same sufficiently narrow cell. Between one group and \(b_\mu\) groups, randomize independently of these quantiles to achieve the desired expected group count \(s_\mu/w_\mu\). For \(b_\mu=0\) use no key.

With the same \(K\asymp1/p\) binning, a shared key may be finite: partition its cell by the union of at most \(n(K+1)\) bin boundary quantiles from all the blocks using it. This produces the exact same binned label tuples using entropy at most \(\log K+O_n(1)\) per group. Truncate countably many endpoint cells at removed mass \(o(p)\), separately within each mode, leaving its weight and thus \(\nu\) unchanged. This costs negligible additional funding. Send the pooled bad-only inactive labels, fund the strict high labels and good-only surplus as before. The hidden seed comprises the mode, cell, grouping choice and the group keys; conditional on it, the private singleton draws are independent and the other labels deterministic. Its entropy is at most \(\sum s_\mu L+O(\log L+1)\).

The entropy of one representative bin per group or singleton is at least \(\log K-O(\log L+1)\) on average after conditioning on the cell: its unconditional marginal density was bounded, and conditioning on the cell costs at most the cell entropy. Distinct representatives are independent given the cell, mode and grouping. Their joint entropy thus offsets all singleton contributions and one logarithm for each group in the sum of marginal entropies. Observed total correlation is at most \(\sum_\mu(a_\mu w_\mu-s_\mu)L+O(\log L+1)\). Informative seed bits are bounded by the seed entropy, and the converse proves the same leading boundary for them. This completes the construction.

\section{Scope and programs}\label{sec:scope}
The fixed-game classification depends on fixed payoff gaps; its additive constants need not be uniform when the bad-state table changes with \(p\). The submodular joint frontier is uniform on the stated class. It prices entropy and informative bits, not the log support of the seed. In the signed case the carry cutoff may have to grow to finance arbitrarily small strict slack. Neither theorem is a statement about the total length of the private messages, nor about the bit rate of an asymptotic source-coding protocol.

The accompanying programs check finite certificates and constructions in exact rational arithmetic. The first, \texttt{check\_classification.py}, checks supplied permutation and dual certificates, and closure and deletion, in four small fixtures. The next two, \texttt{check\_tc\_coefficient.py} and \texttt{check\_iterated.py}, check rational certificates for two coefficient examples: a leading coefficient \(5/3\), and the pair of coefficients \((1,1)\) of a three-actor example. The first of them also builds a finite signal whose rank incentives are checked exactly; the total-correlation formula it prints for that signal is derived by hand from the checked histograms. The program \texttt{check\_hierarchy.py} checks the forced and open cuts of the depth chain of Section~\ref{sec:depth} for three, four and five actors (other sizes can be given on the command line). The program \texttt{check\_radix.py} builds two exact key-sharing designs on the same connected four-player graph. It checks the prescribed rank order, decoding, rational good-state funding and full adoption by least-equilibrium iteration. One extra hidden bit reduces total correlation by exactly one bit in these finite designs while leaving all individual message marginals identical. A sixth program, \texttt{check\_independent.py}, written from the statements of the text alone, runs the recursive test over every vertex of the set of dual weights, computes the coefficients \(\beta_j\) by exact linear programs, and builds the seed constructions of Section~\ref{sec:feas} with the least equilibrium computed directly. These are construction and certificate checks, not estimates of the theorems' asymptotic optima.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, Astra~6.2 (OpenAI) and Claude Fable~5.2 (Anthropic), inside his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the results, their proofs, the first programs and the first draft were obtained mainly with Astra~6.2; Claude Fable~5.2 was used for the further checks described below and for the corrections that came out of them. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, Claude Fable~5.2, which checked the arguments separately and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} Theorems~\ref{thm:classification}, \ref{thm:expansion}, \ref{thm:joint} and~\ref{thm:generaljoint} are proved in the text; the proofs contain no computer-assisted step. The first two sentences of Theorem~\ref{thm:classification}, on feasibility, restate in our setting the sequential obedience characterization of Morris, Oyama and Takahashi \cite[Theorem~1 and Theorem~A.1]{MOT}, and the two seed constructions of Section~\ref{sec:feas} are theirs \cite[Appendix~A.1.2 and Supplement~B.2.4]{MOT}; the text keeps the short argument because the constructions are used later. What is new is the recursive test that separates bounded from logarithmic hidden cost, the statements on total correlation, the dependence expansion of Theorem~\ref{thm:expansion}, the joint frontier of Theorem~\ref{thm:joint} and the joint region of Theorem~\ref{thm:generaljoint}. Quoted from the companion text \cite{AtCorr} and not proved here: the strict feasibility test of Section~\ref{sec:joint} (for these payoffs also the strict sequential obedience condition of \cite{MOT} in potential form) and the properties of the principal slack partition; the recursive split construction and its pair-scale comparison are written out here as well. Also quoted: the results of the works discussed under related work. Every proof was checked again, step by step, in a separate AI-assisted check. It found no false theorem. The objects of the dependence expansion and of the joint region, which the first draft used without definition (cut paths, the prefix--suffix polytope, internal and forced gaps, midpoints, aggregate witnesses, rare feasibility and glued blocks), are now defined in Section~\ref{sec:expansion}; the common quantile cell of Section~\ref{sec:generaljoint} is now constructed; the upper bound of Theorem~\ref{thm:expansion} and the bookkeeping of its polynomial algorithm are now written out; feasibility under public disclosure in Theorem~\ref{thm:classification} is now argued; the abstract no longer says that saving one hidden bit forces one extra bit of dependence, which the frontier shows only up to a bounded error; and the introduction now says that the trichotomy is specific to full adoption. The coefficients \(\beta_j\) were computed independently from the definitions of Section~\ref{sec:expansion} by exact rational linear programs: \((1)\), \((1,1)\) and \((1,1,1)\) for the chain of Section~\ref{sec:depth} with two, three and four actors, \(5/3\) and \((1,1)\) for the two three-actor examples of the programs. Theorems~\ref{thm:classification} and~\ref{thm:expansion} together imply that the cost is bounded exactly when every \(\beta_j\) is zero and logarithmic exactly when \(\beta_0\ge1\); this was tested on random monotone integer games that are weakly but not strictly feasible, 758 with two players and 530 with three, running the recursive test with every vertex choice of the dual weights that could be reached. There was no inconsistency, the answer never depended on the choice of the dual weights, and no three-player game had more than two positive coefficients. The program \texttt{check\_independent.py}, written from the statements of the text alone, ran the recursive test over every vertex of the set of dual weights for 13 fixed games and 1{,}754 random ones with two to four players, and compared it with a direct bounded witness and with the coefficients \(\beta_j\); no case disagreed with the text. It also built the seed constructions of Section~\ref{sec:feas} with the least equilibrium computed directly: in three bounded games the geometric seed gave full adoption from \(p=2^{-4}\) to \(2^{-20}\) with seed entropy at most \(6.69\) bits, and in two logarithmic games the uniform seed gave full adoption with seed entropy between \(\log_2(1/p)\) and \(\log_2(1/p)+2\), while the geometric seed failed at \(p\le2^{-8}\), as it must. The total correlation of the finite signal of \texttt{check\_tc\_coefficient.py}, computed from its law, agrees with the formula that program prints to within \(10^{-11}\) bits. The five programs that came with the first draft reproduced their recorded output exactly, apart from line endings. References to Morris, Oyama and Takahashi are to the article and its supplement (Theorem~1, Appendix~A.1, Supplement~B.2.4, Proposition~B.5 and Section~6.5); the other works are cited only for their main stated results, and we have not checked their proofs. We did not find earlier work that proves a bounded-or-logarithmic classification of the hidden randomness needed for implementation in the least equilibrium, an iterated-logarithm expansion of total correlation, or a frontier between hidden seed entropy and observed dependence in a game.

\textbf{Limits:} Actions are binary and there are two states. Theorems~\ref{thm:classification}, \ref{thm:expansion} and~\ref{thm:generaljoint} concern a fixed game: their constants depend on it and need not be uniform when the payoffs change with \(p\). Theorem~\ref{thm:joint} is uniform on its class but assumes submodular costs and full adoption. The constants in the \(O(1)\) terms are not computed. The lower bounds rest on the proofs alone: no program tests a lower bound as a statement about all experiments, and the polynomial algorithm of Section~\ref{sec:computing} was not implemented. The programs that came with the first draft check supplied certificates on fixed small games: \texttt{check\_classification.py} optimizes nothing and builds no signal; the total-correlation formula printed by \texttt{check\_tc\_coefficient.py} is derived by hand from the checked histograms; \texttt{check\_hierarchy.py} covers three to five actors by default and its filtering steps rest on arguments stated in comments, not on a linear program over the face; \texttt{check\_radix.py} uses one fixed prior \(p=1/3\) and a graph with fixed edge weights, not the example with a bridge \(r^\beta\) of Section~\ref{sec:joint}. The random tests use small integer gains and at most three players, apart from four four-player games. The upper bound of Theorem~\ref{thm:expansion} and the bookkeeping of its algorithm, as now written, were checked again in a final separate check, which rebuilt the upper-bound construction in exact arithmetic for the three-actor chain of Section~\ref{sec:depth}, with the least equilibrium computed from all-low for \(p=2^{-4},2^{-6},2^{-8}\); the program is not included. The independent computation of the coefficients and the consistency test on random games were made with separate programs that are not included. The statements quoted from \cite{AtCorr} rest on that text. The checks share the limits of AI-assisted checking, and the results have not yet been peer reviewed.

{\sloppy\textbf{Programs and saved outputs:} The six programs are written in Python~3 and are at \url{https://github.com/tatashbar/hidden-randomness-coordination-games}, in the folder \texttt{code}. They use the standard library and exact rational arithmetic; \texttt{check\_independent.py} uses floating point only for entropies. \texttt{check\_classification.py}, \texttt{check\_tc\_coefficient.py}, \texttt{check\_iterated.py} and \texttt{check\_hierarchy.py} (each a few seconds) and \texttt{check\_radix.py} (under half a minute) are the programs described in Section~\ref{sec:scope}. \texttt{check\_independent.py} has five modes, run one at a time: \texttt{fixtures} (under a minute) runs the recursive test and the coefficient programs on 13 fixed games; \texttt{random} and \texttt{boundary} (from under a minute to a few minutes per saved run) do the same on random games, all of them or only those that are weakly but not strictly feasible; \texttt{construct} (about 2 minutes) builds the seed constructions of Section~\ref{sec:feas} and computes their least equilibrium; \texttt{tcformula} (under 10 seconds) computes the total correlation of the signal of \texttt{check\_tc\_coefficient.py} from its law. The file \texttt{code/README.md} gives the command of each program and what it does not check; the saved outputs are in \texttt{code/outputs}. The proofs establish the bounds; the programs check finite certificates and constructions.\par}

\end{document}